\documentclass[11pt,reqno,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[letterpaper,textwidth=6in,textheight=8.83in,centering]{geometry}
\usepackage{microtype,needspace}
\DeclareMicrotypeSet[expansion]{body}{encoding=T1,family=lmr,series=m}
\UseMicrotypeSet[expansion]{body}
\usepackage[unicode,colorlinks,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\hypersetup{pdfauthor={Rui Lv},pdftitle={Canonical Embeddings and Projective Complexity at the Second Uncountable Level under Determinacy}}

\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\numberwithin{equation}{section}

\newcommand{\ZF}{\mathsf{ZF}}
\newcommand{\ZFC}{\mathsf{ZFC}}
\newcommand{\DC}{\mathsf{DC}}
\newcommand{\AD}{\mathsf{AD}}
\newcommand{\R}{\mathbb R}
\newcommand{\Pow}{\mathcal P}
\newcommand{\HOD}{\mathrm{HOD}}
\newcommand{\HC}{\mathrm{HC}}
\newcommand{\WO}{\mathrm{WO}}
\DeclareMathOperator{\tc}{tc}
\DeclareMathOperator{\Ord}{Ord}

\DeclareMathOperator{\Coll}{Coll}
\begin{document}
\title[Canonical embeddings under determinacy]{Canonical Embeddings and Projective Complexity at the Second Uncountable Level under Determinacy}
\author{Rui Lv}
\address{College of Science, Xihua University}
\email{lvr@xhu.edu.cn}
\begin{abstract}
We prove that inclusion of the reals between models of determinacy
extends uniquely to an embedding of their second uncountable levels
that preserves and reflects bounded formulas.
In each model we consider sets of hereditary size at most the first
uncountable cardinal, with that cardinal named.
We work in ZFC with transitive class models of ZF that contain all
ordinals, are definable from set parameters and satisfy dependent
choice and determinacy.
We show that, under our coding, two real codes for the same set
in the source still agree in the target even when its first
uncountable ordinal is larger.
For each positive integer $n$, we uniformly translate $\Sigma_n$
formulas with arbitrary parameters and bounded quantifiers in any
position into $\Sigma^1_{n+2}$ formulas on real codes.
We prove that the embedding is $\Sigma_n$-elementary exactly when
the inclusion of the corresponding structures of second-order
arithmetic is $\Sigma^1_{n+2}$-elementary.
\end{abstract}

\maketitle

\section{Introduction}

Solovay's coding theorem \cite[Fact~4.16]{Chan} says that under
the axiom of determinacy every subset of $\omega_1$ can be read
from a real by a fixed formula in the universe constructible
from that real. Consider first the case in which every real of one model of
determinacy belongs to a second model with a larger $\omega_1$.
Reading a code in the second model extends the subset it codes
in the first. To obtain a map on subsets, we must show that two
codes which agree below the first $\omega_1$ still agree below
the second. Since a subset of $\omega_1$ can itself code a
membership relation, the same question arises for the sets
represented by such relations. We ask when this procedure gives
an embedding and how much truth the embedding preserves.

We work in $\ZFC$ when comparing models. Let $X$ and $Y$ be
transitive proper classes containing all ordinals, first-order
definable from set parameters and satisfying
\[
                          T_D=\ZF+\DC+\AD .
\]
Class assertions are understood for each fixed definition and
each standard formula. Write $\R=\Pow(\omega)$, identifying reals
with binary sequences and coding sequences of integers by their
graphs. For each $X$ let
\[
 \theta_X=\omega_1^X,\qquad
 H_X=\{x\in X:X\models\exists f\,(f:\tc(\{x\})\hookrightarrow\theta_X)\}.
\]
Here $\tc(\{x\})$ is the transitive closure of $\{x\}$, including
$x$ itself. We call $H_X$ the second level of $X$ since its
ordinals are precisely those below $\omega_2^X$. We take
$\theta_X$ as a distinguished constant and write $\HC^X$ for the
hereditarily countable sets of $X$. A $\Delta_0$-elementary
embedding preserves and reflects all bounded formulas.

\begin{mainthm}\label{thm:A}
There is a $\Delta_0$-elementary embedding
\[
                    j:(H_X,\in,\theta_X)\longrightarrow
                                      (H_Y,\in,\theta_Y)
\]
if and only if $\R^X\subseteq\R^Y$. If such an embedding exists, it is unique.
It fixes $\HC^X$ pointwise and satisfies $j(A)\cap\theta_X=A$
for every $A\in\Pow(\theta_X)^X$.
\end{mainthm}

Write $j_{XY}$ for the unique embedding of Theorem~\ref{thm:A}
when it exists. Its graph is a set in the outer universe.
The inclusion $\R^X\subseteq\R^Y$ already gives $H_X\subseteq H_Y$.
If $\theta_X<\theta_Y$, inclusion fixes $\theta_X$, whereas
$j_{XY}$ must send it to $\theta_Y$. When the two ordinals
agree, $j_{XY}$ is inclusion.

The proof uses real codes twice. In Section~\ref{sec:codes} we
apply the strategy construction in the proof of
\cite[Fact~4.16]{Chan} to code a membership relation with a
distinguished point. Its collapse at that point gives an element
of $H_X$. Given finitely many such real codes, we use the tables of
\cite[Definition~3.1 and Theorem~3.2]{Spectra} to obtain a
code for one auxiliary model containing them all.
In Section~\ref{sec:comparison} an elementary map of this model
fixes the codes and sends $\theta_X$ to $\theta_Y$. Thus codes
with the same value in $H_X$ still have the same value in $H_Y$.

To prove uniqueness, we first note that any $\Delta_0$-elementary embedding
from $(H_X,\in,\theta_X)$ to $(H_Y,\in,\theta_Y)$ fixes every real of $X$.
Lemma~\ref{lem:certificate} shows that the value of a code has
a certificate in $H_X$ verifiable by a bounded formula. The embedding carries the certificate to $H_Y$ and fixes the
real code. The image of the set must therefore be the value
of that same code at height $\theta_Y$.

\subsection{The degree of elementarity}
Let $\mathcal R_X=(\omega,\R^X;0,1,+,\cdot,<,\in)$ be the
two-sorted structure of second-order arithmetic. Since $j_{XY}$
fixes numbers and reals, its restriction to these two sorts is
inclusion. How much of the elementarity of $j_{XY}$ can be read
off from this inclusion? On the set-theoretic side we use the
L\'evy hierarchy with bounded quantifiers allowed anywhere
(Section~\ref{sec:bounded}). On the arithmetic side the projective
hierarchy counts alternating blocks of real quantifiers.

\begin{mainthm}\label{thm:B}
Suppose $\R^X\subseteq\R^Y$. For every $n\geq1$,
\[
    j_{XY}\text{ is }\Sigma_n\text{-elementary}
        \quad\Longleftrightarrow\quad
           \mathcal R_X\prec_{\Sigma^1_{n+2}}\mathcal R_Y .
\]
The left side allows all parameters from $H_X$, and the right
side all number and real parameters from $\mathcal R_X$.
In particular $j_{XY}$ is elementary if and only if
$\mathcal R_X\prec\mathcal R_Y$.
\end{mainthm}

Under the same inclusion $\R^X\subseteq\R^Y$, the comparison
at level one has an ordinal form. For each
$p\in\R^X$, let $\lambda_X(p)$ be the supremum in $X$ of the
order types of well-orders on subsets of $\omega$ whose codes
are lightface $\Delta^1_3$ relative to $p$. Define $\lambda_Y(p)$
in the same way. Corollary~\ref{cor:ordinal} gives
$\lambda_Y(p)\leq\lambda_X(p)$, with equality for every such $p$
if and only if $j_{XY}$ is $\Sigma_1$-elementary.

There is a close precedent for the two-level difference.
In $\ZFC$, L\"ucke, Schindler and Schlicht
\cite[Lemma~3.1]{LSS} obtain $\Sigma_1(\kappa,a)$ definitions
of $\Sigma^1_3(a)$ sets of reals for uncountable cardinals
$\kappa$. Assuming $M_1^\#(A)$ exists for every $A\subseteq\omega_1$,
they characterize $\Sigma^1_3(a)$ sets of reals as those
$\Sigma_1(A)$-definable for some $A\subseteq\omega_1$ that is
$\Sigma^1_2(a)$ in the codes \cite[Lemma~3.3]{LSS}.
Assuming a proper class of Woodin cardinals, they show that
for a universally Baire set $B$ of reals, every set of reals
that is $\Sigma_1(\omega_1)$-definable over
$(H(\omega_2),\in,B,\mathrm{NS}_{\omega_1})$ belongs to
$\Sigma^1_3(B)$ \cite[Lemma~3.7]{LSS}.
In Theorem~\ref{thm:B} the language has only membership and the
distinguished ordinal. The parameters can be arbitrary elements
of $H_X$ because each parameter and its image have a common
real code.

To see where the two extra levels enter, first consider a formula
with all its unbounded quantifiers in front.
Section~\ref{sec:read} gives a $\Delta^1_3$ test for its bounded
matrix on real codes. We choose the definition whose first block
merges with the last block of the prefix. This leaves two extra
blocks. In the reverse translation, a rank function on a tree
serves as a witness in the second level (Section~\ref{sec:prenex}).

For a general formula, an unbounded existential quantifier
may occur within the scope of a bounded universal quantifier.
To range over the members of a coded set, we keep the relation
and move its distinguished point to a predecessor.
Each predecessor is an ordinal. With the other data fixed,
all well-order codes for that ordinal give the same answer. Lemma~\ref{lem:ordinal}
lets us quantify over such ordinals without raising the
projective complexity.

These translations are effective in a single universe of $T_D$.
With $\omega_1$ named, every $\Sigma_n$ formula for $n\geq1$
is equivalent on all tuples from the second level to one with
$n$ alternating unbounded blocks followed by a bounded matrix
(Theorem~\ref{thm:normal}). The ordinal quantification argument under determinacy handles
the bounded quantifiers here, even though Collection can fail
in the second level. For $n\geq2$ we can also eliminate the
constant.

In the pure membership language, $\Sigma_1$ formulas on number
and real inputs still admit a single existential block and define
exactly the $\Sigma^1_2$ relations. For ordinal inputs consider
the assertion that every predecessor of $\xi$ injects into
$\omega$. This is a pure $\Sigma_1$ definition of
$\xi\leq\omega_1$ on the ordinals of the second level.
No single existential block followed by a bounded matrix defines
the same cut there, even with fixed hereditarily countable
parameters (Proposition~\ref{prop:exception}).

\subsection{A restriction with full elementarity}
Even $\Sigma_1$ reflection can fail for $j_{XY}$. In
Section~\ref{sec:examples} we give an example assuming an
increasing $\omega$-sequence of Woodin cardinals with a
measurable cardinal above them. We now ask when $j_{XY}$ restricts to an elementary map
between two-sorted structures. In each model the two sorts
are the countable ordinals and the solutions of a fixed
set-theoretic problem.

Fix a real $z\in\R^X\cap\R^Y$ and a formula $\varphi$ of set
theory. In $X$ the solutions form the family
\[
 S_X=\{A\in\Pow(\theta_X)^X:
                   L[A,z]\models\varphi(A,\theta_X,z)\}.
\]
The two sorts of $\mathfrak S_X$ are $\theta_X$ and $S_X$,
with the ordinal order and membership of ordinals in solutions.
We may add any fixed finite list of relations of the form
\[
                 L[\vec A,z]\models\psi(\vec A,\vec\xi,\theta_X,z)
 \qquad(A_i\in S_X,\ \xi_j<\theta_X).
\]
Use the same formulas and $z$ for $Y$. We interpret quantifiers
as restricted to their sorts, allowing the solution sort to be
empty.

\begin{mainthm}\label{thm:C}
Suppose $\R^X\subseteq\R^Y$ and $Y$ regards $S_Y$ as
well-orderable. Then $X$ regards $S_X$ as well-orderable, and
the map from $\mathfrak S_X$ to $\mathfrak S_Y$ that sends
each $\xi<\theta_X$ to $\xi$ and each $A\in S_X$ to $j_{XY}(A)$
is elementary.
\end{mainthm}

By \eqref{eq:relative}, $j_{XY}$ sends each solution to a
solution. A quantifier over $S_Y$, however, also ranges over
any solutions outside the image of $S_X$. By
Theorem~\ref{thm:thin}, the well-orderability hypothesis in $Y$
is equivalent there to the countability of each family
$\{A\cap\beta:A\in S_Y\}$~for~$\beta<\theta_Y$.

In Section~\ref{sec:solutions} we choose a real in $X$ that codes a
valid table of bits. In $Y$ the same real codes a valid table
covering every infinite $\beta<\theta_Y$, even if $\beta$ is
uncountable in $X$. For each $B\in S_Y$ and each infinite
$\beta<\theta_Y$, countability of the projection at $\beta$
in $Y$ lets us read $B\cap\beta$ from the table.
For a fixed formula and its parameters we choose one auxiliary
model. A shift argument applied separately to each solution
puts all of $S_Y$ in this model. We then recover $S_X$ there
using $A=j_{XY}(A)\cap\theta_X$ for $A\in S_X$.
A shift on this common model, as in the proof of Theorem~\ref{thm:A}, now transfers truth
for quantifiers over both sorts.

Section~\ref{sec:examples} applies Theorem~\ref{thm:C} to branches
with constructible initial segments. In either model, if
$A\subseteq\omega_1$ and $A\cap\beta\in L$ for every
$\beta<\omega_1$, then $A\in L$. The example of failed reflection shows that requiring
well-orderability only in the source does not suffice.
Even when both solution domains are well-orderable, the
conclusion can fail if the models evaluate the defining formula
in their own universes instead of in $L[A,z]$.

\smallskip\noindent\emph{References.}
For \cite{CK,Chan,CJT,KW,LSS,Neeman} we use the numbering in
the authors' manuscripts.

\section{Two uses of real codes}\label{sec:codes}

We work first in a single universe of $T_D$. Write $\theta=\omega_1$,
$\nu=\omega_2$, and
\[
 H=\{x:\tc(\{x\})\text{ admits an injection into }\theta\}.
\]
Here $\tc(\{x\})$ includes $x$. The set $H$ is transitive and
$H\cap\Ord=\nu$. Indeed, every ordinal below the rank of $x$
occurs as the rank of some member of $\tc(\{x\})$, by induction on
rank. Fix an injection of $\tc(\{x\})$ into $\theta$. For each $\alpha<\operatorname{rank}(x)$,
take the least image of an element of rank $\alpha$.
These images give an injection of $\operatorname{rank}(x)$ into $\theta$. Thus $x\in V_\nu$, and Separation gives the set $H$.
The equality $H\cap\Ord=\nu$ follows from the definition of $\nu$.
All size bounds in the definition of $H$ refer to injections; we
do not replace them by the nonexistence of an injection in the
opposite direction.

\subsection{Codes for elements of the second level}
Solovay's coding theorem gives a single formula for reading
subsets of $\theta$ in universes of the form $L[t]$ with $t$ real
\cite[Fact~4.16]{Chan}. We shall use this formula in two ways.
A real $t$ always determines a subset $D_\theta(t)$ of $\theta$.
If this subset codes a well-founded extensional relation with a
distinguished point, we can also read off an element $F_\theta(t)$
of $H$ by collapsing the relation. We specify the formula for
$D_\theta$ because the uniqueness argument in
Section~\ref{sec:comparison} requires a bounded check of the
collapse.

Write $\WO$ for the codes of well-orders on subsets of $\omega$,
allowing the empty domain, and $|w|$ for the order type of $w\in\WO$.
Use non-strict orders, so the diagonal specifies the domain
even for a singleton.
Use recursive encodings of plays, strategies and sequences of reals.
In the game of \cite[proof of Fact~4.16]{Chan}, player II answers a
well-order by a sequence of well-orders listing the elements of an
initial segment of the prescribed set of ordinals. At input type
$\gamma$ the list has to agree with that set strictly below $\gamma$.
Use the theorem for the set
\[
                  \{0\}\cup\{\xi+1:\xi\in A\}
                  \qquad(A\subseteq\theta).
\]
The extra zero permits a nonempty list even for $A=\varnothing$;
repetitions are allowed. To decide whether $\xi\in A$, we ask whether on every input of type
$\xi+2$ some row of II's response has type $\xi+1$.

More precisely, let $D(t,\xi)$ say in $L[t]$ that $t$ codes a
strategy for II and that the top of $\Coll(\omega,\xi+2)$ forces
the following:
\begin{quote}
For every real coding a well-order of type $\xi+2$, some row of
the response given by $t$ codes a well-order of type $\xi+1$.
\end{quote}
Use finite sequences from $\xi+2$ ordered by extension for the
collapse. The test is false for a malformed strategy. Put
\begin{equation}\label{eq:D}
 D_\lambda(t)=\{\xi<\lambda:D(t,\xi)\},\qquad
 \Pow(\theta)=\{D_\theta(t):t\in\R\}.
\end{equation}
The first equality defines the reading at any ordinal $\lambda$.
For the second, fix $A$ and let $t$ code a winning strategy
for II in the game for the padded set. For each $\xi<\theta$ apply the forcing
test in the proof of \cite[Fact~4.16]{Chan} to this same $t$
at $\alpha=\xi+1$. On every input of type $\alpha+1$ the list
agrees with the padded set at $\alpha$, so the test holds
exactly when $\xi\in A$. No claim about winning strategies
is needed for arbitrary $t$. The test for a given bit is absolute
between transitive universes
that contain $t$ and all ordinals, since both use the same $L[t]$. In particular $D_\lambda(t)\in L[t]$.
For relative constructibility we use the predicate convention.
The levels are absolute and $L[t]$ satisfies $\ZFC$
\cite[Exercises~8F.19--8F.21]{Mos}. The same absoluteness
of the levels holds for a fixed finite list of predicates, by
the same recursion on set structures.

For any infinite initial ordinal $\lambda$, order pairs from
$\lambda\times\lambda$ first by maximum and then lexicographically.
Let $p(i,j)$ be the order type of the strict predecessors of $(i,j)$.
The order has type $\lambda$, by induction on infinite initial
ordinals. Indeed, the predecessors of a pair with maximum
$\gamma$ lie in $(\gamma+1)^2$. This square is finite or, by
induction at $|\gamma+1|$, has cardinality less than $\lambda$.
Thus every proper initial segment has type below $\lambda$,
and the diagonal has type $\lambda$. The index is absolute, since it uses
only pairs up to the same maximum.

\Needspace{8\baselineskip}
\begin{definition}\label{def:F}
Use $D_\lambda(t)$ to specify a domain $d\subseteq\lambda$ and
a relation $E$ on $d$ by
\[
 i\in d\ \longleftrightarrow\ p(0,i)\in D_\lambda(t),\qquad
 i E j\ \longleftrightarrow\ p(1,p(i,j))\in D_\lambda(t)
 \quad(i,j\in d).
\]
The code is valid if $0\in d$ and $E$ is well-founded and extensional.
On valid codes let $F_\lambda(t)$ be the value at $0$ of the
Mostowski collapse \cite[Theorem~III.5.14]{Kunen}.
On other codes it~is~undefined.
\end{definition}

Every $x\in H$ is $F_\theta(t)$ for some $t$. Transfer membership
on $\tc(\{x\})$ to a subset of $\theta$ by an injection sending
$x$ to $0$, and apply \eqref{eq:D}. A one-point domain suffices for
the empty set. Conversely the range of the collapse is transitive
and has size at most $\theta$. Validity and the collapse can be
computed in $L[t]$: well-foundedness descends to the inner model
and a rank function there proves it upwards. We obtain
\begin{equation}\label{eq:union}
 H=\bigcup_{t\in\R}
 \{x\in L[t]: L[t]\models |\tc(\{x\})|\leq\theta\}.
\end{equation}
In the forward direction the injection is already available in
$L[t]$ from the collapsed domain. In the reverse direction the
injection in $L[t]$ still works in the universe.

\subsection{Codes for auxiliary models}\label{subsec:tables}
We next code an auxiliary model by a real $b$. In
Section~\ref{sec:comparison} we shall choose the model to contain
two given reals $t$ and $t'$ so that we can compare their
readings at both heights. We recall the table conditions
of \cite[Definition~3.1]{Spectra}.

For a recursively axiomatized extension $T$ of $\ZF+\DC$, a
real $b$ gives tables of answers to membership-language formulas.
The table on a finite order $n$ has addresses
\[
       c_i\ (i<n),\qquad u_{s,k}\ (s\subseteq n,\ k\in\omega)
\]
with supports $\{i\}$ and $s$. The test $G_T(b)$ requires the
following.
\begin{enumerate}
\item Each table satisfies the equality, substitution and truth
clauses, with witnesses in that table, and affirms the axioms of
$T$. Increasing injections of finite orders preserve~answers.
\item The $c_i$ are strictly increasing ordinals. An address has
rank below $c_i$ if its support lies strictly before $i$. Whenever
its rank is below $c_i$, moving the part of its support after $i$
to any increasing tail of the same length after $i$ does not change the value of the address. Equality is tested on the combined support.
\item On any well-order on a subset of $\omega$ there is no
infinite descending membership sequence of addresses. Relations
are read on the finite union of the supports~in~question.
\end{enumerate}

By the decoding theorem \cite[Theorem~3.2]{Spectra}, the test
is lightface $\Pi^1_2$. If $G_T(b)$ holds, the tables on ordinal
indices yield a transitive class $M_b\models T$ containing all
ordinals. Every element has an address, and the answers are
correct for each standard formula. Write $d_i$ for the ordinal
represented by $c_i$. Every increasing relabeling of the indices
therefore induces an elementary map of $M_b$ into itself.
Transitive universes of $\ZF+\DC$ with the same ordinals agree
on the test and the interpretation of a common code. Indeed,
ranks witness well-foundedness on set orders, and the low-rank
collapses use only well-orderable addresses.
Thus $M_b\subseteq L[b]$.

To obtain a code we work in $\ZFC$. If a transitive set model
of $T$ has measurable ordinal height, then for any prescribed
real $r$ of that model there is a code $b$ with $G_T(b)$ and
$r\in M_b$ \cite[Lemma~3.4 and Proposition~3.5]{Spectra}.

\Needspace{7\baselineskip}
\begin{lemma}\label{lem:supply}
In $T_D$, for each real $r$ there is a code $b\in\HOD_r$
satisfying $G_{\ZFC}(b)$ with $r\in M_b\subseteq\HOD_r$.
\end{lemma}
\begin{proof}
Here $\HOD_r$ allows the single fixed parameter $r$. It is a
model of $\ZFC$ by the argument for $\mathrm{HOD}[A]$ in
\cite[Chapter~13]{Jech}, and contains $r$ since $r\subseteq\omega$.
By Solovay's theorem the club
filter on $\theta$ is a normal $\theta$-complete ultrafilter
\cite[Theorem~2.13 and Corollary~2.14]{KW}. The restriction of this filter to $\HOD_r$ belongs to $\HOD_r$
because the restriction is definable from $r$ and all its
members lie in $\HOD_r$.
Normality and completeness hold in particular for the functions
and sequences in that class. Thus $\theta$ is measurable there.
In $\HOD_r$, measurability makes $\theta$ strongly inaccessible
\cite[Theorem~2.8]{Kan}, so $V_\theta^{\HOD_r}$ is a transitive model of $\ZFC$ containing
$r$. Working in $\HOD_r$, apply \cite[Proposition~3.5]{Spectra}
to $V_\theta^{\HOD_r}$ with the prescribed real $r$. The resulting code belongs to
$\HOD_r$, and decoding it in the original universe gives the
same $M_b$.
\end{proof}

\subsection{Moving a supremum}\label{subsec:shift}
Fix a successful code $b$ and put
\[
                  e_\lambda=\sup_{i<\lambda}d_i
            \qquad(\lambda\text{ a nonzero limit ordinal}).
\]
Every element of $M_b$ of rank below $d_i$ has an address supported
below $i+\omega$: move the tail just past $i$. In particular, for
$i<\theta$ there are only countably many ordinals below $d_i$.
Since $d_i\geq i$, we have
\begin{equation}\label{eq:count}
                         e_\theta=\theta.
\end{equation}
This computation takes place in the universe containing the code.
It does not identify $\omega_1^{M_b}$~with~$\theta$.

\begin{lemma}\label{lem:shift}
For nonzero limits $\rho\leq\lambda$, the relabeling which fixes
indices below $\rho$ and takes $\rho+\xi$ to $\lambda+\xi$ induces an
elementary map $s:M_b\to M_b$ fixing $V_{e_\rho}^{M_b}$ pointwise and
taking~$e_\rho$~to~$e_\lambda$.
\end{lemma}
\begin{proof}
If $x\in M_b$ has rank below $d_i$ for some $i<\rho$, we can
move the tail of the support of an address for $x$ to finitely
many positions between $i$ and $\rho$. The relabeling fixes this address and hence fixes $x$.
For the second assertion choose an address for $e_\omega$
supported below $\omega+\omega$. Such an address exists since
$e_\omega\leq d_\omega$, with $c_\omega$ available in case of
equality. For a nonzero limit $\tau$, leave the natural indices
of this address alone and replace $\omega+k$ by $\tau+k$.

The new ordinal is above every $d_i$ for $i<\tau$. Indeed, the
order pattern of $i$ among the finitely many natural indices of
the address can be realized below $\omega$. If the new ordinal
were greater than $e_\tau$, take an address for $e_\tau$ supported
below $\tau+\omega$. Move the combined supports below $\tau$
into $\omega$ in order, fixing the natural indices, and replace
$\tau+k$ by $\omega+k$. Under this relabeling the address obtained from $e_\omega$
again denotes $e_\omega$. Let $\alpha$ be the new value of
the address chosen for $e_\tau$. Our supposition gives
$\alpha<e_\omega$. Fix the relabeling just chosen. Since $\tau$
is a limit, we can insert an index $i<\tau$ above the finite
lower support. For every sufficiently large $n<\omega$ we can
extend the relabeling by sending $i$ to $n$. The comparison
$d_i<e_\tau$ then gives $d_n<\alpha$, with the same $\alpha$
for all such $n$. This contradicts the definition of $e_\omega$.
Thus replacing $\omega+k$ by $\tau+k$ in the original address
for $e_\omega$ gives an address for $e_\tau$. The relabeling
that induces $s$ takes the address obtained for $\rho$ to the
one obtained for $\lambda$, so $s(e_\rho)=e_\lambda$.
\end{proof}

\section{The canonical embedding}\label{sec:comparison}

Work in the outer universe of $\ZFC$ and suppose
$\R^X\subseteq\R^Y$. Write $\theta=\theta_X$ and $\eta=\theta_Y$.
Every ordinal below $\theta$ has a real code in $X$, so
$\theta\leq\eta$. By \eqref{eq:union} we already have
$H_X\subseteq H_Y$. When $\theta<\eta$, the inclusion fixes $\theta$, whereas an embedding
in the language with the distinguished constant must send
$\theta$ to $\eta$.

\subsection{Changing the height}
If two codes represent the same element of $H_X$, do they still
agree at height $\eta$? To compare them we can choose an auxiliary
model for this pair alone. More generally, given a finite tuple
of reals in $X$, apply Lemma~\ref{lem:supply} in $X$ to their
recursive join. The resulting real $b$ also
belongs to $Y$. The class $M_b$ is the same in $X$, in $Y$ and
in the outer universe. Applying \eqref{eq:count} first in $X$ and
then in $Y$ gives
\[
                         e_\theta=\theta,\qquad e_\eta=\eta
\]
for this one sequence of indiscernibles. By Lemma~\ref{lem:shift}
we have an elementary map $s$ of $M_b$ into itself fixing the
given reals and all ordinals below $\theta$, with $s(\theta)=\eta$.

For each real $t$ in the tuple, the computation of $F_\theta(t)$
inside $M_b$ agrees with that in $X$, since both computations
agree with $L[t]$. At height $\eta$, $M_b$ and $Y$ likewise agree with $L[t]$.
Since $s$ fixes $t$ and sends $\theta$ to $\eta$, validity at $\theta$ is equivalent to validity at
$\eta$ and, on~valid~codes,
\[
                     s(F_\theta(t))=F_\eta(t).
\]
Taking two valid codes together shows that they give the same
value at $\theta$ if and only if they do so at $\eta$.
We may therefore define $j_{XY}$ on all of $H_X$ by
\begin{equation}\label{eq:j}
                  j_{XY}(F_\theta(t))=F_\eta(t)
                     \qquad(t\in\R^X\text{ valid at }\theta).
\end{equation}
Its graph is a set in the
outer universe by Replacement on the valid reals. No simultaneous
choice of representatives is involved. Applying this argument
to a code for $\theta$ gives $j_{XY}(\theta)=\eta$. For a bounded
formula, put codes for all its arguments in the same $M_b$.
Transitivity gives absoluteness of the formula at both ends, so
elementarity of $s$ gives preservation and reflection~by~$j_{XY}$.

Write $j=j_{XY}$. Using a root code for $D_\theta(t)$ together
with $t$ gives
\begin{equation}\label{eq:direct}
                    j(D_\theta(t))=D_\eta(t).
\end{equation}
In particular $j(A)\cap\theta=A$ for $A\in\Pow(\theta)^X$.
For $x\in\HC^X$, include a real coding a countable copy of
$(\tc(\{x\}),\in,x)$ along with a root code for $x$. The countable
copy and hence its collapse are fixed, so $j(x)=x$.
At equal heights \eqref{eq:j} is inclusion. Equality of the reals
implies equality of the heights and of the two sets $H_X,H_Y$.
For $\R^X\subseteq\R^Y\subseteq\R^Z$ the very same code gives
$j_{XZ}=j_{YZ}\circ j_{XY}$.

In Section~\ref{sec:solutions} we use the following fact about
relative constructibility. If a set passes the defining test at
height $\theta$, its image under $j$ passes the corresponding
test at height $\eta$.
Let $\vec A$ be a finite tuple of sets of ordinals in $H_X$, $z\in\R^X$, and
$\vec\xi$ a finite tuple of ordinals below $\theta$. For every
fixed formula $\psi$,
\begin{equation}\label{eq:relative}
\begin{split}
 &L[\vec A,z]\models\psi(\vec A,\vec\xi,\theta,z)\\
 &\hspace{12mm}\Longleftrightarrow\
 L[j(\vec A),z]\models\psi(j(\vec A),\vec\xi,\eta,z).
\end{split}
\end{equation}
Here $j$ acts coordinatewise. Include $z$ and root codes for
$\vec A$ in one model as above. Relativize $\psi$ there to the
indicated constructible class and apply $s$. The relativizations
are correct by absoluteness of the levels of the relative
constructible hierarchy. Agreement on these tests alone does not give elementarity
on the full second levels.

\subsection{A bounded check for the value of a code}
The construction uses elementary maps on auxiliary classes. For uniqueness we start instead with an arbitrary
$\Delta_0$-elementary embedding. Its action will be determined
by a definition of the value of a code with witnesses in the
second level.

\Needspace{6\baselineskip}
\begin{lemma}\label{lem:certificate}
In $T_D$ the relation $F_\theta(t)=x$, false on invalid codes,
has a definition over $H$ by a single existential block followed
by a bounded formula, with $\theta$ as the only added constant.
\end{lemma}
\begin{proof}
Fix a real $t$. We first show that $L_\theta[t]$ suffices to
compute every bit of $D_\theta(t)$. We then give bounded checks
for the construction of this level and for the collapse that
yields $x$. In $\HOD_t$ the ordinal $\theta$ is measurable
by the proof of Lemma~\ref{lem:supply}. Thus it is strongly
inaccessible there, and also in $L[t]\subseteq\HOD_t$. Indeed,
a short cofinal map or an injection of $\theta$ into the power
set of a smaller ordinal in $L[t]$ would persist in $\HOD_t$.
In particular
\begin{equation}\label{eq:low}
                        L_\theta[t]=V_\theta^{L[t]}.
\end{equation}
For the nontrivial inclusion use relative condensation
\cite[Exercise~8F.22(iii)]{Mos} inside $L[t]$. By rank induction
the members of a given $x\in V_\theta^{L[t]}$ occur below
$\theta$. Regularity and $|x|<\theta$ put them all in one
$L_\alpha[t]$ with $\omega\leq\alpha<\theta$. Condensation puts
$x$ itself below $\alpha^+<\theta$.

\smallskip\noindent\emph{The forcing test.}
For $\xi<\theta$, the two models in the comparison
$L_\theta[t]\subseteq L[t]$ have the same collapse poset for
$\xi+2$. By \eqref{eq:low} the smaller model satisfies $\ZFC$.
A generic filter over $L[t]$ meets every dense set in the smaller
model. The two extensions have the same reals. Indeed, in $L[t]$
we may name a real by a sequence of maximal antichains, one per
bit, labeling each condition with the value it forces for that bit
\cite[Theorems~14.6 and~14.7(i)(c)]{Jech}.
The poset has rank below $\theta$, so this sequence also has rank
below $\theta$ and hence belongs to $L_\theta[t]$ by \eqref{eq:low}.
Both extensions recognize the same codes of
types $\xi+2$ and $\xi+1$, by absoluteness of well-foundedness
and order type. The response of $t$ is computed from the input
real. Hence the two extensions agree on the assertion in the
definition of $D$. If the top condition forced this assertion in
one model but not in the other, some condition in the common
poset would force its negation in the latter model. Passing to a
generic extension of $L[t]$ through that condition would contradict
the agreement just proved. This argument in $L[t]$ requires no
choice of generics in the determinacy universe.

\smallskip\noindent\emph{The constructible levels.}
We describe the witnesses and their bounded checks. Supply the
sequence of levels through $\theta$ for the construction with
predicate $t$, starting with the empty set. Supply, for each
level, the finite assignments and the satisfaction relation for
that set structure, interpreting the predicate by restriction.
The following checks use only quantifiers bounded by the supplied
sets or the given parameters.
\begin{itemize}
\item Supply $\omega$ as the least nonzero limit ordinal and the
tables for the arithmetic of syntax. Check the recursion equations
on natural numbers, including the domains of the tables.
Finite sequences over a given set are checked by length: the
empty sequence starts the list, all one-step extensions by members
of the set occur, and each entry of positive length is such an
extension. Check that the entries are functions of the asserted
lengths.
\item Check the satisfaction clauses on formula numbers and
assignments. The witness clause quantifies over the given level.
At each successor, require that each formula with a tuple
of parameters from the current level defines a member of the
next level, and that every member arises
this way. Equality with the defined subset is checked in both
directions. At a limit check equality with the union, again in
both directions.
\item For each $\xi\in\theta$ check the bit of $D_\theta(t)$
by the fixed forcing formula relativized to~the~last~level.
\end{itemize}
Here and below tables indexed by tuples can be supplied as graphs;
projections of a coded pair are bounded by its members. Recursive
syntactic tests may equivalently use finite computations coded
by integers, with addition and multiplication checked by recursion.
These conventions do not require a set of all subsets of a level.
Induction on formulas and on levels identifies the supplied
tables uniquely where used. In $L[t]$ each level below $\theta$ has
size less than $\theta$ by inaccessibility and \eqref{eq:low}.
Their union has size $\theta$. All the assignments and truth
tables use only finite tuples from this union, formula numbers
and level indices. Thus~in~$L[t]$ the entire system has hereditary
size at most $\theta$, and the same injection works in the
original universe.

\smallskip\noindent\emph{The root.}
Supply the graph of $p$ on $\theta\times\theta$ and check that
it is an order isomorphism onto $\theta$ for the specified order.
Check $d,E$ by Definition~\ref{def:F}, require $0\in d$, and
supply an injective function $h$ on $d$ such that
\[
                   h(i)=\{h(k):k E i\},\qquad h(0)=x .
\]
Both inclusions in the first equality are bounded checks. The values
strictly decrease in rank along predecessors, and injectivity
gives extensionality. Thus a successful check gives exactly the
true collapse. Conversely the actual collapse has transitive
range indexed by $d$; its graph and the other tables have
hereditary size at most $\theta$. All the witnesses therefore
belong~to~$H$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:A}]
Let $k:(H_X,\in,\theta_X)\to(H_Y,\in,\theta_Y)$ be any
$\Delta_0$-elementary embedding. It fixes the finite ordinals
and $\omega$, and therefore every real of $X$ by the bounded
subset test and preservation and reflection of membership.
This already implies $\R^X\subseteq\R^Y$. Given $x\in H_X$,
take $t\in\R^X$ with $x=F_{\theta_X}(t)$. Apply $k$ to the
witnesses of Lemma~\ref{lem:certificate}. The bounded checks
hold in $H_Y$ for $t,\theta_Y,k(x)$, so $k(x)=F_{\theta_Y}(t)$.
This is \eqref{eq:j}, proving uniqueness.
\end{proof}

\section{Reading bounded formulas from reals}\label{sec:read}

Return to a single universe of $T_D$. A formula over $H$ may have
$\theta$ as a constant. On the projective side we use the
two-sorted structure of arithmetic with its actual reals. All
translations below are effective on formulas and permit the same
additional real parameters on both sides. Classes without such
parameters are lightface. By a uniform $\Delta^1_3$ test we mean
two $\Sigma^1_3$ tests, one for each answer.

\Needspace{8\baselineskip}
\begin{lemma}\label{lem:read}
For each fixed formula $\psi$, the following test on reals $r$
is uniformly $\Delta^1_3$:
\[
                         L[r]\models\psi(r,\theta).
\]
The two tests can be obtained effectively from $\psi$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:supply} to the input real $r$ and fix
the resulting code $b$, so that $r\in M_b$. A real in $M_b$
has an address supported on natural indices. Indeed, moving its
finite support into $\omega$ preserves the assertion that it is
a subset of $\omega$ and every one of its bits. Asking for such
an address for $r$ uses only arithmetic in $b,r$: for the $k$th
bit consult the table with the formula for membership of the
finite ordinal $k$.

We can also locate $e_\omega$ arithmetically. On the recursive
order $\omega+\omega$ ask for an ordinal address at most
$d_\omega$, above every $d_n$ for $n<\omega$, such that every
smaller ordinal address is at most some $d_n$. This checks all
smaller ordinals, since each ordinal below $d_\omega$ has an
address in this order. The test therefore locates exactly
$e_\omega$, including the possibility $e_\omega=d_\omega$.

Read the relativization of $\psi$ to $L[r]$ at these two addresses.
By Lemma~\ref{lem:shift} the answer is unchanged on replacing
$e_\omega$ by $e_\theta=\theta$. Since $L[r]$ is the same for
every such $M_b$, all successful codes give the same answer.
For either sign, ask for a real $b$ satisfying $G_{\ZFC}(b)$ and
addresses giving that answer. The code test is $\Pi^1_2$ and the
remaining requirements are arithmetic.
\end{proof}

\Needspace{7\baselineskip}
\begin{corollary}\label{cor:root}
Validity, equality of values and truth of bounded formulas on
root codes are uniformly $\Delta^1_3$. For sets of ordinals, the individual
$L[\vec A,z]$ tests on the left of \eqref{eq:relative} have the
same complexity on codes for their arguments. Truth tests return false on invalid inputs.
\end{corollary}
\begin{proof}
Use for $r$ the join of the input reals. In $L[r]$ one can form
each $D_\theta(t)$ using its own $L[t]$, check validity and take
the collapse. Bounded truth is absolute between transitive
structures containing the arguments, and the relative constructible
classes agree. Apply Lemma~\ref{lem:read} to these computations.
\end{proof}

We shall also use a code $(t,w)$ with $t$ valid and $w\in\WO$
such that $|w|\in d$. The pair denotes the value of the collapse at $|w|$, which
need not be the root $0$. We allow a well-order code
by itself to denote its order type, and $\theta$ as a separate
argument. Integers and reals may be given directly. All these
conventions preserve Corollary~\ref{cor:root}, including the tests
for the domain and edge relation: the additional computations
are absolute in the same $L[r]$. In particular, changing $w$
to any other code of the same type changes none of the answers.

\section{Alternating blocks and projective formulas}\label{sec:prenex}

We count only unbounded set quantifiers. A $\Sigma_n^{\rm p}$ formula consists of $n$ alternating blocks
of such quantifiers, beginning with an existential block,
followed by a bounded formula.
Dummy variables are permitted. The dual class is $\Pi_n^{\rm p}$.
In this section the bounded quantifiers are all in the matrix.
We write $\Sigma_n^{\rm p}(H;\theta)$ for the relations so defined
on finite products of $\omega$ and $\R$, allowing the constant
$\theta$. We omit the semicolon and constant for the pure
membership language. As before, real parameters can be allowed
on both sides of each equality.

\subsection{From sets to reals}
For $n\geq1$ a $\Sigma_n^{\rm p}$ formula with $\theta$ has
a $\Sigma^1_{n+2}$ translation on codes for \emph{arbitrary}
parameters of $H$. Replace unbounded set quantifiers by real
quantifiers on root codes, conjoining validity for an existential
and using it as antecedent for a universal. Each guard can be
moved past subsequent quantifiers since it does not mention their
variables and the real domain is nonempty. By
Corollary~\ref{cor:root} the resulting matrix, including the
guards, is $\Delta^1_3$. Use its $\Sigma^1_3$ definition if the
last block is existential and its $\Pi^1_3$ definition otherwise.
The adjacent blocks of the same kind combine, leaving $n+2$
blocks. The same argument works for direct number and real inputs.

\subsection{A rank certificate}
For the converse one must verify that the witnesses in the
projective tree representation are small in the sense defining $H$.
Compare the use of Shoenfield absoluteness in
\cite[Lemma~3.1]{LSS}.

\begin{lemma}\label{lem:rank}
For each $\Pi^1_2$ predicate $K(r)$ there is a
$\Sigma_1^{\rm p}$ formula $C_K$ such that, whenever
$\theta\leq\lambda<\nu$,
\[
                  K(r)\quad\Longleftrightarrow\quad
                         H\models C_K(\lambda,r).
\]
\end{lemma}
\begin{proof}
Use Shoenfield's tree for $\neg K$
\cite[Lemma~8F.8 and its proof]{Mos}. For each uncountable
ordinal $\lambda$ it gives a tree $B_\lambda(r)$ on
$\omega\times\lambda$ with a branch exactly when $\neg K(r)$
holds. Recall the finite tests in that representation. In the
normal form $\exists y\,(T(r,y)\text{ is well-founded})$ for
$\neg K(r)$, $T$ is a recursive tree relative to $r,y$ on
finite strings of integers. A node of $B_\lambda(r)$ proposes
part of $y$ and labels below $\lambda$ for an initial list of
potential nodes of $T$. Labels must decrease on extensions in
$T$. At length $k$ one can test the first $k$ computations for
$k$ steps using the available input, deferring unresolved queries.
Every violation is eventually tested. The countable ranks of
well-founded integer trees suffice for these labels.

In $H$ ask for the finite string domain, $B_\lambda(r)$, and a
function on the tree with ordinal values decreasing along immediate
extensions. Check string formation as in
Lemma~\ref{lem:certificate}, using all pairs in
$\omega\times\lambda$ as possible next letters. Check tree
membership in both directions by the finite tests just described.
The labels in a string require only ordinal comparisons. All
checks, including the decrease of the function, are bounded.

Since $\lambda<\nu$, we can inject $\lambda$ into $\theta$ and
hence also inject the finite string domain into $\theta$. Fix
the resulting well-order of the strings. If the tree has no
branch, the immediate-extension relation is well-founded.
If this relation were ill-founded, some nonempty set of nodes
would contain an immediate successor of each of its members.
Starting at any node in that set and always taking the least
such successor would give a branch. We may therefore assign the actual
node ranks. Their range is an initial segment of the ordinals: by the rank recursion
each smaller ordinal is attained below any node of greater rank.
Taking the first node of each rank in the chosen well-order
injects that segment into $\theta$. Hence the whole rank function
belongs to $H$: its transitive closure uses only the nodes, their
finite constituents, ordinals below $\lambda$, the initial
segment of ranks and finite assemblies of these objects. Conversely any certified decrease
precludes a branch. This proves the equivalence without any
regularity assumption on $\nu$.
\end{proof}

\begin{proposition}\label{prop:prenex}
For every $n\geq1$,
\[
                        \Sigma_n^{\rm p}(H;\theta)=\Sigma^1_{n+2}.
\]
Also $\Sigma^1_2\subseteq\Sigma_1^{\rm p}(H)$.
\end{proposition}
\begin{proof}
For the remaining inclusion in the equality, keep the first $n$
real blocks and restrict their variables in $H$ to subsets of
$\omega$. One can supply $\omega$ in the first block with its
bounded defining condition. If the last retained block is
existential, the remaining predicate is $\Pi^1_2$. Apply
Lemma~\ref{lem:rank} with $\lambda=\theta$ and merge its witnesses
into that block. For a universal last block take the negation
of the certificate for the complementary predicate. The real
restrictions move to the matrix as before.

For the last assertion use the integer-tree normal form
$\exists y\,(T(r,y)\text{ is well-founded})$ directly. Supply
$y$, the tree and a decreasing rank function. All can be taken
hereditarily countable, and no uncountable ordinal is needed
as a parameter.
\end{proof}

It already follows that the comparison in Theorem~\ref{thm:B}
holds for the prenex classes. Choose a code for each of the finitely many source parameters.
By \eqref{eq:j} each code also represents the image of its parameter, so
projective agreement applies to the same translation in both
structures.
Conversely use Proposition~\ref{prop:prenex}: the real parameters
are fixed and the ordinal parameter goes to its required value.
It remains to handle an unbounded existential within the scope
of a bounded universal.

\section{Bounded quantification and the prenex exception}\label{sec:bounded}

Let $\Sigma_0=\Pi_0=\Delta_0$. We take $\Sigma_{n+1}$ to be
the least class containing $\Pi_n$ and closed under finite
conjunctions and disjunctions, bounded quantifiers of either
kind and unbounded existential quantification. Take $\Pi_{n+1}$
dually. These are syntactic classes, with negations pushed to
the atoms. We use the notation of Section~\ref{sec:prenex}
without the superscript for their definable relations.

\subsection{Quantification over countable ordinals}

The following game lets one answer a bounded family of challenges
without choosing witnesses indexed by all countable ordinals.
For the related boundedness and ordinal basis arguments at odd
levels see Kechris \cite[Theorems~1.1 and~1.2]{Kechris}.
For $m=3$ the assertion below is the dual of the ordinal
quantification lemma in \cite[Lemma~3.7]{Common}. The same game works at even levels.

\Needspace{9\baselineskip}
\begin{lemma}\label{lem:ordinal}
Let $m\geq3$ and let $P(r,w)$ be $\Sigma^1_m$. Suppose that for each fixed $r$, the truth of $P(r,w)$ for
$w\in\WO$ depends only on $|w|$. Then
\[
                         \forall w\in\WO\ P(r,w)
\]
is $\Sigma^1_m$, uniformly in the given definition.
\end{lemma}
\begin{proof}
Write $P(r,w)$ as $\exists u\,K(r,w,u)$ with $K$ in
$\Pi^1_{m-1}$. In a game on integers, I writes $v$ and II writes
$w$ and a sequence of witnesses $u_*,u_0,u_1,\ldots$, using a
fixed recursive interleaving. Player II wins if $v\notin\WO$ or
if all the following hold:
\begin{enumerate}
\item $w\in\WO$ and there is an order embedding of $v$ into $w$;
\item $K(r,w,u_*)$ holds;
\item for each $i$ in the domain of $w$, $K(r,w_i,u_i)$ holds,
where $w_i$ codes the strict initial segment below $i$.
\end{enumerate}
In the first condition the embedding test alone is analytic.
The well-order tests are coanalytic, and $m-1\geq2$. Thus II's
payoff is $\Pi^1_{m-1}$. In (3) the universal quantifier over
positions can be combined with the first universal real block
of $K$. Existence of a winning strategy for II is
$\Sigma^1_m$, since the universal real quantifier over opposing
plays joins the leading universal block.

Suppose II has a winning strategy and let I play any $v\in\WO$.
The embedding gives $|v|\leq |w|$. In case of equality, $u_*$
witnesses $P(r,w)$. Otherwise there is an $i$ at position $|v|$
in $w$, and $u_i$ witnesses $P(r,w_i)$. In either case invariance
of $P$ gives $P(r,v)$, even if the same witness fails for $v$.
Conversely suppose $P(r,v)$ holds for every such $v$. A winning
strategy for I would give a continuous function of II's moves
with range in $\WO$. Analytic boundedness
\cite[Exercise~4A.6]{Mos} gives a countable strict upper bound
on all the types in this range. To use the version for orders
on all of $\omega$, append a copy of $\omega$ to each coded
order and enumerate the resulting infinite domain in increasing
order of its integer codes. This Borel operation only increases
the order type. Fix a single code $w$ for a countable ordinal strictly
above every order type that I can produce with this strategy.
By countable choice take witnesses for $w$ and all its strict
initial segments, filling unused positions arbitrarily. Playing
this fixed output defeats the strategy. Determinacy now gives
II a winning strategy.
\end{proof}

Existential quantification over $\WO$ preserves $\Sigma^1_m$
directly. Taking complements gives both quantifiers for
$\Pi^1_m$ as well. Invariance is required on every presentation
of each ordinal, not just on a chosen system of representatives.

\subsection{Changing the root}
Suppose the parameter $a$ is represented by $(t,w)$ as at the
end of Section~\ref{sec:read}. Let $h$ be the collapse of the
relation $E$ on $d$ read from $t$. For any~formula~$\psi$~we~have
\begin{equation}\label{eq:reroot}
\begin{split}
 &H\models\forall y\in a\ \psi(y,\vec x)\\
 &\quad\Longleftrightarrow\
 \forall v\in\WO\
 \bigl[(|v|\in d\ \land\ |v| E |w|)\ \longrightarrow\
              H\models\psi(h(|v|),\vec x)\bigr].
\end{split}
\end{equation}
On the right, read the consequent only when the guard holds,
using $(t,v)$ for $y$ and keeping the codes for $\vec x$
unchanged, even if $a$ is among those parameters.
As $|v|$ ranges over the predecessors of $|w|$ in $E$, the
values $h(|v|)$ exhaust $a$. We need no separate real code
for any of these values. The guard is $\Delta^1_3$ and the
bracketed condition depends only on $|v|$. For $a=\theta$
use all $v\in\WO$ and the ordinal $|v|$ itself; for a directly
coded ordinal restrict to smaller~order~types.

\begin{proposition}\label{prop:full}
For $n\geq1$, truth of a $\Sigma_n$ formula with constant $\theta$
on codes for arbitrary $H$-arguments has a uniform
$\Sigma^1_{n+2}$ definition. The dual assertion holds for $\Pi_n$.
\end{proposition}
\begin{proof}
Induct on the formation of the classes, allowing a free variable
to be represented by a root code, a pair $(t,w)$ as in
Section~\ref{sec:read}, or a well-order code for its ordinal
value. Thus the induction hypothesis applies again after a
change of root. Bounded formulas have
both third-level definitions by Corollary~\ref{cor:root}. For the first unbounded existential quantifier, use the
$\Sigma^1_3$ definition and restrict the quantifier to valid
root codes. The new real quantifier then joins the first
existential block. For $n\geq2$ a $\Pi_{n-1}$ formula
has a $\Pi^1_{n+1}$ translation. An existential real quantifier
with the validity guard gives a $\Sigma^1_{n+2}$ formula.
Further existential quantifiers and finite conjunctions and
disjunctions stay at that level.

For a bounded universal apply Lemma~\ref{lem:ordinal} to
\eqref{eq:reroot}. A bounded existential uses the same guard
conjunctively. On invalid tuples of old arguments put a fixed
false answer, so invariance holds there too. Negation on valid
inputs gives the dual induction, since validity itself is
$\Delta^1_3$. For directly supplied number or real inputs one
may first existentially guess root codes with the prescribed
values, using Corollary~\ref{cor:root}, and use the dual procedure
for universal formulas.
\end{proof}

\Needspace{8\baselineskip}
\subsection{Returning to set formulas}

\begin{theorem}\label{thm:normal}
Work in $T_D$. For $n\geq1$, every $\Sigma_n$ formula over
$(H,\in,\theta)$ is effectively equivalent to a $\Sigma_n^{\rm p}$
formula on all tuples from $H$. For $n\geq2$ we may omit $\theta$
from the prenex formula even if it occurs in the original formula.

For relations on finite products of $\omega$ and $\R$ we have
\begin{align*}
       \Sigma_n(H;\theta)&=\Sigma^1_{n+2} &&(n\geq1),\\
       \Sigma_1(H)&=\Sigma^1_2,\\
       \Sigma_n(H)&=\Sigma^1_{n+2} &&(n\geq2).
\end{align*}
On those inputs the same equalities hold for the prenex classes.
All assertions have their~dual~versions.
\end{theorem}
\begin{proof}
Given $\varphi(\vec x,\theta)$ in $\Sigma_n$, translate it on
root codes by Proposition~\ref{prop:full}. Translate the resulting
projective formula back by Proposition~\ref{prop:prenex} to a
$\Sigma_n^{\rm p}$ formula $\rho(\vec t,\theta)$ on reals.
Then over $H$ we have
\[
 \varphi(\vec x,\theta)\ \longleftrightarrow\
 \exists\vec t\ \Bigl[
    \bigwedge_i\bigl(t_i\subseteq\omega\ \land\
                             F_\theta(t_i)=x_i\bigr)
     \ \land\ \rho(\vec t,\theta)\Bigr].
\]
For the forward implication, choose a root code for each $x_i$.
Conversely, the equalities $F_\theta(t_i)=x_i$ ensure that
$\rho$ is evaluated on valid codes for the given tuple.
The code equalities stand for the existential certificates of
Lemma~\ref{lem:certificate}. Their witnesses and $\omega$ go in
the first block. We never quantify boundedly over a set of all
reals in $H$.

To eliminate $\theta$ when $n\geq2$, put a candidate ordinal
$\lambda>\omega$ in the first existential block. In the second
block, quantify over all $f\in H$ and require that $f$ is not
an injection from $\lambda$ into any $\beta\in\lambda$.
The restrictions to reals in $\rho$ do not apply to $f$. In $H$ this singles out
$\theta$: a smaller ordinal above $\omega$ injects into $\omega$,
and any ordinal strictly between $\theta$ and $\nu$ injects
into $\theta$, with the respective injections in $H$. Thus
we can substitute $\lambda$ throughout.

On number and real inputs, Proposition~\ref{prop:full} gives the
projective upper bound, and Proposition~\ref{prop:prenex} gives
the reverse inclusion already in prenex form with $\theta$.
For $n\geq2$ the preceding substitution removes $\theta$ from
that form without adding a block.

It remains to bound pure $\Sigma_1$ truth on numbers and reals.
If $H\models\varphi(\vec r)$, take a countable elementary
substructure of $(H,\in)$ containing the parameters and every
member of their transitive closures. At each step use countable
choice for all existential instances with parameters so far,
and use $\DC$ to iterate these extensions. The collapse map fixes $\vec r$, so the resulting transitive
set $B$ satisfies $\varphi(\vec r)$. Conversely
any such countable transitive set is included in $H$, and
$\Sigma_1$ truth goes upwards by induction on the stated syntax:
a bounded universal has exactly the same domain in both structures.

Existence of a countable transitive $B$ containing $\vec r$
and satisfying $\varphi(\vec r)$ is $\Sigma^1_2$. Ask for a real coding a well-founded extensional relation on
a subset of $\omega$. Since the inputs are numbers and reals,
$\tc(\{r_1,\ldots,r_k\})$ has a presentation arithmetic in $\vec r$.
Include in the code an isomorphism from this presentation onto
a predecessor-closed part of the relation, marking the image
of each $r_i$. The matching
and satisfaction checks are arithmetic for a fixed formula;
one may also supply a satisfaction table. Only well-foundedness
needs a $\Pi^1_1$ test. Proposition~\ref{prop:prenex} supplies the
reverse inclusion already for the pure prenex class. Complementation
finishes~the~proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Suppose first that $\mathcal R_X\prec_{\Sigma^1_{n+2}}\mathcal R_Y$.
Choose root codes in $X$ for a given tuple of $H_X$-parameters.
By \eqref{eq:j} these very reals represent the image tuple in $Y$.
Proposition~\ref{prop:full} gives the same projective formula
at both ends, so its truth agrees. Conversely translate any
$\Sigma^1_{n+2}$ formula by Proposition~\ref{prop:prenex}.
The map fixes numbers and reals and sends $\theta_X$ to
$\theta_Y$. Thus $\Sigma_n$ elementarity gives the required
projective agreement. Even in the pure language, elementarity here allows us to use
$\theta_X$ as a source parameter, and $j_{XY}(\theta_X)=\theta_Y$. Taking all
finite levels gives the equivalence for full elementarity.
\end{proof}

\subsection{The exception at level one}
In the pure language, every $\Sigma_1$ formula on number and
real inputs has a $\Sigma_1^{\rm p}$ equivalent. This can
fail for a formula with an ordinal input. Consider
\begin{equation}\label{eq:P}
 P(\xi):\quad \xi\text{ is an ordinal and }
                 \forall\beta\in\xi\ \exists f\ (f:\beta\hookrightarrow\omega).
\end{equation}
Supplying $\omega$ existentially makes this a pure $\Sigma_1$
formula. It holds exactly of the ordinals at most $\theta$.

\begin{proposition}\label{prop:exception}
No pure $\Sigma_1^{\rm p}$ formula, even with fixed hereditarily
countable parameters, defines \eqref{eq:P} on the ordinals of $H$.
\end{proposition}
\begin{proof}
Suppose that $\exists u\,\chi(u,\xi,a)$ defines \eqref{eq:P} on
the ordinals of $H$, where $\chi$ is bounded and $a$ is hereditarily
countable, coding a finite tuple if necessary. A finite block of witnesses may be coded by a single tuple,
since its projections can be checked by bounded quantifiers.
Since $P(\theta)$ holds, fix $u$ with $H\models\chi(u,\theta,a)$.
Put a root code for $u$ and
a real coding a countable copy of the rooted transitive closure
of $a$ in one $M_b$ by Lemma~\ref{lem:supply}. This model contains
$u,a$ and an injection of $\tc(\{u\})$ into $\theta$ by the
computation of the root code. The bounded assertion holds there.

Let $s:M_b\to M_b$ be the shift of Lemma~\ref{lem:shift}
for $\rho=\theta$ and $\lambda=\theta+\omega$.
By \eqref{eq:count}, $e_\theta=\theta$. Since $a$ is hereditarily
countable, its rank is below $\theta$, so $s(a)=a$.
Write $\gamma=s(\theta)=e_{\theta+\omega}>\theta$.
Also $\gamma\leq d_{\theta+\omega}<\nu$: all predecessors of
that indiscernible have addresses below $\theta+\omega+\omega$,
a set of positions of cardinality $\theta$. Applying $s$ to the injection obtained above gives, in $M_b$,
an injection of $\tc(\{s(u)\})$ into $\gamma$.
In the ambient determinacy universe, compose this injection
with an injection of $\gamma$ into $\theta$. Thus $s(u)\in H$. By bounded absoluteness, $H\models\chi(s(u),\gamma,a)$,
so $H\models\exists u\,\chi(u,\gamma,a)$. This contradicts the
claimed definition of $P$.
\end{proof}

The shift here acts on $M_b$ and deliberately moves $\theta$
within a single universe. It is not a self-embedding of the
structure in Theorem~\ref{thm:A}. The same example explains the
obstruction to Collection. A set in $H$ collecting injections
for every $\beta<\theta$ would be well-orderable. Fix a well-order of the collecting set. For each $\beta<\theta$,
let $f_\beta$ be the first injection of $\beta$ into $\omega$
in this well-order. Transport the order on $\beta$ to the
range of $f_\beta$.
The resulting real codes have distinct order types, giving
an injection of $\theta$ into $\R$, contrary to determinacy
\cite[Theorem~2.13]{KW}, \cite[Fact~3.20]{CJT}.

\Needspace{7\baselineskip}
\subsection{An ordinal criterion at level one}\label{subsec:ordinal}

For $Z=X,Y$ and $p\in\R^Z$, define in $Z$
\[
 \lambda_Z(p)=\sup\{\,|w|: w\in\WO\cap\Delta^1_3(p)\,\}.
\]
Here the bits of $w$ must be lightface $\Delta^1_3$ relative to
$p$ in $Z$. This is the countable ordinal usually denoted by
$\delta^1_3(p)$, not the supremum for boldface prewellorderings
of the reals \cite[Exercise~4C.8]{Mos}.

\begin{corollary}\label{cor:ordinal}
Suppose $\R^X\subseteq\R^Y$. For each $p\in\R^X$,
$\lambda_Y(p)\leq\lambda_X(p)$, with equality exactly when
$\mathcal R_X$ and $\mathcal R_Y$ agree on all $\Sigma^1_3$
sentences with $p$ as their only real parameter. Consequently
\[
 j_{XY}\text{ is }\Sigma_1\text{-elementary}
 \quad\Longleftrightarrow\quad
 \forall p\in\R^X\ \bigl(\lambda_X(p)=\lambda_Y(p)\bigr).
\]
\end{corollary}

\begin{proof}
Fix $p$. In each $Z$ let $U_Z\subseteq\omega$ consist of the
indices of the true $\Pi^1_3(p)$ sentences in the same effective
enumeration, with numerals allowed.
We will prewellorder the true indices so that $U_Y$ is an
initial segment of $U_X$ consisting of whole equivalence classes.
In each model $Z$ the quotient will have order type $\lambda_Z(p)$. Internally $U_Z$ is
$\Pi^1_3(p)$ and not $\Sigma^1_3(p)$, by universal parametrization
and diagonalization \cite[Theorems~3F.6 and~3F.7]{Mos}.
For uniformity in the index, the last universal real block can
check that every correct arithmetic satisfaction table gives
the required answer.

\smallskip\noindent\emph{The same comparison in both models.}
Write $n\in U_Z$ as $\forall a\,R(p,n,a)$, where $R$ is
$\Sigma^1_2$ and $a$ ranges over Baire space. Use the construction
of a $\Sigma^1_2$-norm on $R$ in
\cite[Theorems~4A.3 and~4B.1--4B.3]{Mos}, treating $p$ as a
variable. Namely, use a fixed reduction of the coanalytic
witness relation to well-orders and take the least order type
among witnesses. This gives the same two $\Sigma^1_2$ formulas
in both models for the comparisons
\[
 u\mathrel{\triangleleft^*}v
 \quad\Longleftrightarrow\quad
 R(u)\land\bigl(\neg R(v)\lor\varphi(u)\mathrel{\triangleleft}\varphi(v)\bigr)
 \qquad(\triangleleft\ \in\{<,\leq\}),
\]
where $\varphi$ is the norm computed locally. Take the reduction
to give a linear order for every candidate witness. For $u\leq^*v$, choose a witness for $u$ and consider its
well-order. Require that no candidate order for $v$ embed
into any proper initial segment of this well-order. For $u<^*v$,
forbid embeddings into the whole order. An ill-founded order
cannot embed in either case, and each prohibition is coanalytic.

For indices $m,n$, players I and II write $a,b$, respectively,
alternating integers. With $u=(p,m,a)$ and $v=(p,n,b)$, use
the tests
\[
                 \text{I}: v<^*u,\qquad \text{II}: u\leq^*v .
\]
Let $W_{\rm I}(m,n)$ say that I has a strategy avoiding II's test,
and $W_{\rm II}(m,n)$ that II has a strategy avoiding I's test.
If at least one index belongs to $U_Z$, the tests are complementary
on every play, so exactly one strategy assertion holds by $\AD$
in $Z$. We need no such conclusion when both indices are false.
On $U_Z$ the relation $m\preceq_Z n$ given by $W_{\rm II}(m,n)$ is the
prewellordering of the first periodicity theorem
\cite[proof of Theorem~6B.1]{Mos}. Indeed, II can copy, and
strategies for II compose by feeding the output of the first
to the second. If I wins for $(m,n)$, II can follow I's strategy in the
game for $(n,m)$, using only the opponent's earlier moves.
The strict inequality forced by I in the first game implies
the weak inequality required of II in the reversed game.
This proves totality. If $m_{i+1}\prec_Z m_i$ for all $i$, choose
winning strategies for I in the games $(m_i,m_{i+1})$. Play them
with $b_i=a_{i+1}$. In each round all of I's moves depend only
on earlier rounds, so recursion produces all these plays at once.
They give a strictly decreasing sequence of ordinals
$\varphi(p,m_i,a_i)$, a contradiction.

When just one index is false,
the player writing for that index can play a fixed counter\-example
to its universal quantifier. Thus if only $m$ is false,
$W_{\rm I}(m,n)$ holds; if only $n$ is false, $W_{\rm II}(m,n)$ holds.

The argument in \cite[Lemma~3.1]{Common} compares a model with the ambient
universe by taking a true initial segment. Here we compare
two models that need not be nested.
For a given strategy the existence of a compatible play passing
the opposing test is $\Sigma^1_2$. Hence the strategy check is
$\Pi^1_2$ and both strategy assertions are $\Sigma^1_3(p)$.
By Shoenfield absoluteness \mbox{\cite[Theorem~8F.10(i)]{Mos}}, compare
each model separately with the outer universe. Every witnessing
strategy in $X$ belongs to $Y$ and still passes its check.
The same argument for witnesses to $n\notin U_X$ gives
$U_Y\subseteq U_X$. Suppose $n\in U_Y$ and $m\preceq_X n$. The strategy witnessing
$W_{\rm II}(m,n)$ in $X$ still works in $Y$. If $m\notin U_Y$,
only $W_{\rm I}(m,n)$ could hold in $Y$, a contradiction. For two indices
in $U_Y$, the winning side in $X$ must still win in $Y$.
Thus the comparisons agree there, and $U_Y$
is an initial segment of $U_X$ consisting of whole equivalence
classes.

\smallskip\noindent\emph{The length of the quotient.}
Work in $Z$ and suppress its subscript. Write $h$ for the order
type of the quotient of $U$. Fix $n\in U$. The test $W_{\rm II}(m,n)$
defines the segment through $n$, since $W_{\rm I}(m,n)$ holds
for every $m\notin U$. The latter test defines the complement
of the segment. On the square of this segment both indices are
true, so the same two tests define the comparison and its negation.
Thus both the segment and its comparison are $\Delta^1_3(p)$.
Taking the least integer in each class gives a $\Delta^1_3(p)$
well-order code. Since the lengths of these segments have
supremum $h$, we obtain the bound $h\leq\lambda(p)$ of
\cite[Exercise~4C.8]{Mos}. There is no last class, since then the segment
would be all of $U$, contrary to $U\notin\Sigma^1_3(p)$.

Suppose $h<\lambda(p)$. Take a $\Delta^1_3(p)$ code $w$ of
type $h$ by restricting a longer such order to the predecessors
of a single integer.
For each true $n$, the quotient of the segment through $n$
embeds into the strict initial segment below some point $i$ of
$w$, since the quotient of $U$ has no last class.
We use this observation to give a $\Sigma^1_3(p,w)$ test for
$n\in U$. Ask for a point
$i$ of $w$, a set $S\subseteq\omega$ containing $n$, and a map
$f$ from $S$ into the strict initial segment below $i$.
Require witnesses to the following strategy assertions:
\begin{enumerate}
\item $W_{\rm II}(m,n)$ for $m\in S$, and $W_{\rm I}(m,n)$ for $m\notin S$;
\item for every ordered pair $m,l\in S$, $W_{\rm II}(m,l)$ if
$f(m)\leq_w f(l)$, and $W_{\rm I}(m,l)$ otherwise.
\end{enumerate}
By countable choice all these strategies can be supplied in
one real, leaving only $\Pi^1_2$ checks. Compare the extension
of a prewellordering in \cite[Exercise~6C.9(a)(iii)]{Mos}.

If $n\in U$, take the segment through $n$ for $S$ and map its
members to their quotient positions in $w$. Since $h$ is a
limit, we may take the next position for $i$.
If $n\notin U$, no true index can be discarded:
for $m\in U$ only $W_{\rm II}(m,n)$ holds. Thus the first requirement forces $U\subseteq S$.
For $m,l\in U$, the second requirement gives
$m\preceq l$ if and only if $f(m)\leq_w f(l)$.
Hence $f$ induces an order embedding of the quotient of $U$
into the strict initial segment of $w$ below $i$, which is
impossible since the quotient and $w$ both have order type $h$.

Finally we can eliminate $w$. Guess its bits and verify each
by the corresponding one of the two $\Sigma^1_3(p)$ definitions
for bit values zero and one. Countable choice combines their
first-block witnesses into one real. Only $w$ passes, so this
would make $U$ itself $\Sigma^1_3(p)$, a contradiction.
Hence $h=\lambda(p)$.

The quotient orders have their actual order types in the outer
universe, since each model supplies an isomorphism to an ordinal.
The initial segment is proper exactly when its length is smaller.
Thus $\lambda_Y(p)=\lambda_X(p)$ exactly when $U_Y=U_X$.
Equality of the two truth sets is agreement on $\Pi^1_3(p)$
sentences, equivalently on $\Sigma^1_3(p)$ sentences by negation.
Taking recursive joins of finite tuples of source reals and
applying Theorem~\ref{thm:B} at $n=1$ proves~the~equivalence.
\end{proof}

\section{Well-orderable solution domains}\label{sec:solutions}

Fix a formula $\varphi$ of set theory and a real $z$. In a
universe of $T_D$ put
\[
 S=\{A\subseteq\theta:L[A,z]\models\varphi(A,\theta,z)\},
 \qquad S\upharpoonright\beta=\{A\cap\beta:A\in S\}.
\]
For the comparison, we need one auxiliary model in which the
solutions at the two heights form exactly $S_X$ and $S_Y$.
In particular, it must contain even those solutions in $Y$ that
lie outside $j_{XY}[S_X]$, if there are any.
We first extract information about a single bounded projection.
We then code a valid table of answers by a real in $X$. If
$\R^X\subseteq\R^Y$, the same real codes a valid table in $Y$.

\subsection{Reading a single projection}
If $v\in\WO$ has type $\beta$, let $a_v(A)$ be the real whose
bit at a point of $v$ records whether the order type below that
point belongs to $A$. Set the remaining bits to zero.

\begin{lemma}\label{lem:traces}
For each such $v$ either every $a_v(A)$ with $A\in S$ is
$\Delta^1_3(v,z)$, or there is an injection of $2^\omega$ into
$S$ whose composition with $A\mapsto a_v(A)$ is continuous and
injective. In particular the first alternative holds whenever
$S\upharpoonright\beta$ is countable.
\end{lemma}
\begin{proof}
By \eqref{eq:D} the set of traces is defined by
\[
      \exists t\in\R\
       [\,D_\theta(t)\in S\ \land\ a=a_v(D_\theta(t))\,].
\]
Let $q$ be the join of $t,v,z,a$. Inside $L[q]$ we compute
$D_\theta(t)$ in $L[t]$. The class $L[D_\theta(t),z]$ is the
same in $L[q]$ and in the ambient universe. Thus
Lemma~\ref{lem:read} gives a $\Delta^1_3$ test for the bracket.
Using its $\Sigma^1_3$ definition, we include $t$ in the first
existential block and obtain a projection of a $\Pi^1_2(v,z)$
relation.

If the projection has a member outside $\Delta^1_3(v,z)$, apply
the witnessed perfect set game of \cite[Lemma~5.2(1)]{Spectra}.
Its hypothesis of boldface $\Sigma^1_2$ determinacy follows from
$\AD$; the strategy bound there uses
\cite[Corollary~6E.2]{Mos} with the present parameters.
The game gives a continuous injection $y\mapsto a_y$ on
$2^\omega$ and, for each $y$, witnesses that include a code $t_y$. Since $a_v(D_\theta(t_y))=a_y$, the map
$y\mapsto D_\theta(t_y)$ is injective, and its composition
with the trace map is continuous and injective. If instead
all traces are $\Delta^1_3(v,z)$, there are only countably many
of them, by counting pairs of definitions with these fixed
parameters.
\end{proof}

In particular, if the projection is countable, then for each
$A\in S$ and each presentation $v$ of $\beta$ there are two
$\Pi^1_3(v,z)$ formulas defining the two bit values of $a_v(A)$.
The indices of these formulas may depend on $v$ as well as on $A$.

\subsection{A table that can be read at both heights}

We want a real in $X$ that still codes a table of answers in
$Y$, even for order types that are uncountable in $X$. We first
describe the answers in a single universe of $T_D$.

Since the indices may vary with the presentation, we consider
all pairs of formulas. Let $B_i(k,n,v,z)$, for $i=0,1$, express
the $i$th member of the $k$th pair in an effective enumeration of
pairs of $\Pi^1_3$ formulas in the integer $n$ and the reals $v,z$.
If exactly one of $B_0(k,n,v,z)$ and $B_1(k,n,v,z)$ holds,
the answer must be the bit $i$ for which $B_i(k,n,v,z)$ holds.

\smallskip\noindent\emph{Two possible answers.}
We use only the comparison game from the proof of
Corollary~\ref{cor:ordinal}. Play it with real parameter
$v\oplus z$ and the two sentence indices
obtained by substituting the numeral for $n$. Write $m_0,m_1$ for the resulting sentence indices, in that order. If I writes $a$, put $u=(v\oplus z,m_0,a)$,
so that $B_0$ says that $R(u)$ holds for every $a$.
Call an answer
\emph{available} if it has the indicated witness:
\begin{enumerate}
\item[(0)] a strategy for II avoiding I's test;
\item[(1)] a strategy for I avoiding II's test.
\end{enumerate}
For a given strategy the check is $\Pi^1_2$, so availability is
$\Sigma^1_3$ uniformly in the indices and parameters.
If $B_0$ is false, I can play a fixed counterexample to its
universal quantifier. Then $R(u)$ fails on every play against
that strategy, so II's test fails and (1) is available.
Similarly, if $B_1$ is false, (0) is available. Thus both answers
are available when both formulas are false. If at least one
formula holds, the tests are complementary, so $\AD$ gives
exactly one available answer. If just one formula holds, the unique available answer is
its position $i\in\{0,1\}$~in~the~pair.

\smallskip\noindent\emph{A test on a cylinder.}
Fix $\omega\leq\beta<\theta$ and give $\beta^\omega$ the product
topology with $\beta$ discrete. For a surjection $g:\omega\to\beta$
let $n_g(\xi)$ be the first occurrence of $\xi$ in $g$. Order these positions by the values that $g$ takes there to obtain a code $v_g$
of $\beta$. The names in \cite[Definition~6.3]{Common}
use two such enumerations, one for the ordinal and one for a
rank bound. Here we use just the enumeration of $\beta$.
For $s\in\beta^{<\omega}$ write $[s]$ for the cylinder
of extensions of $s$. Say that $i\in\{0,1\}$ is \emph{admissible}
at $(\beta,s,k,\xi)$, where $\xi<\beta$, if the set
\begin{equation}\label{eq:cylinder}
 \{g\in[s]: g\text{ is onto and }i\text{ is available at }
                          (k,n_g(\xi),v_g,z)\}
\end{equation}
is nonmeager in $[s]$. For a related use of category on the space of enumerations
of a countable ordinal, see \cite[proof of Theorem~2.2]{Kechris}.
Here we test each answer separately on the cylinder $[s]$.
The two sets in \eqref{eq:cylinder} cover the surjections in
$[s]$, which form a comeager set there. Hence at least one of
the two answers is admissible.
Availability refers to an individual enumeration $g$.
Admissibility tests each bit separately on $[s]$, so pointwise
uniqueness alone does not give uniqueness on the cylinder.

Given a well-order code for $\beta$ with positions marked for
$s,\xi$, admissibility is uniformly $\Sigma^1_3$. This is
the nonmeagerness bound of \cite[Lemma~3.2]{Common}.
We give the argument for the marked alphabet to make the
invariance under relabeling explicit. Use the domain of the
code as the alphabet. Surjectivity and the
first-occurrence computations are arithmetic, so the set in
\eqref{eq:cylinder} is the projection of a $\Pi^1_2$ relation.
By the Baire property \cite[Theorem~2.7]{KW}, nonmeagerness
amounts to being comeager in some nonempty subcylinder.
On that subcylinder play the unfolded Banach--Mazur game of
\cite[Theorem~21.5]{KechrisCDST}. The players choose nested
basic cylinders of shrinking diameter, and II also writes the
witness one digit at a time. By that theorem, if II has a winning strategy, the projection
is comeager in the chosen subcylinder. If I has a winning
strategy, the projection is meager on a nonempty open subset
of that subcylinder. Thus, by $\AD$, comeagerness is
equivalent to the existence of a winning strategy for II.
A single real codes the subcylinder and II's strategy, since
the basis and the set of finite histories are countable.
Once this real is fixed, each legal play by I determines both
the outcome and the witness supplied by II. The universal real
quantifier over I's plays merges with the leading universal
block of the $\Pi^1_2$ check. The initial choice of subcylinder
and strategy therefore gives a $\Sigma^1_3$ test. Relabeling the alphabet by an order
isomorphism preserves the first-occurrence positions and $v_g$;
it carries the cylinder homeomorphically onto its counterpart.

\Needspace{9\baselineskip}
\smallskip\noindent\emph{Recording the answers.}
A table is a subset $C$ of $\theta$ coding one answer at each
$(\beta,s,k,\xi)$ as above. Code the tuple together with the
answer by iterating the ordinal pairing defined just before Definition~\ref{def:F},
including the length of $s$. Require exactly one of the two
resulting positions to belong to $C$ and ignore unused positions.
Call a table \emph{valid for $z$} if all its recorded answers
are admissible. Say that a real $r$ represents a valid table
if $D_\theta(r)$ is~such~a~table.

\begin{lemma}\label{lem:tables}
Some table valid for $z$ is ordinal definable from $z$.
Every valid table has a real representative.
If $\R^X\subseteq\R^Y$, $r,z\in\R^X$ and $D_{\theta_X}(r)$
is valid for $z$ in $X$, then $D_{\theta_Y}(r)$ is valid for
$z$ in $Y$.
\end{lemma}
\begin{proof}
At each input take the least admissible answer and leave unused
positions empty. This definition uses the space $\beta^\omega$
itself, not a choice of presentations for all $\beta$. Existence
of representatives follows from \eqref{eq:D}.

We claim that validity of $D_\theta(r)$ for $z$ is a
$\Sigma^1_3$ condition on $r,z$. Given $w\in\WO$ of infinite
type $\beta$, use integers to mark the positions of $\xi$ and
the finite string $s$ in $w$. For each possible answer, membership
of the corresponding position in $D_\theta(r)$ is $\Delta^1_3$
on these inputs by Lemma~\ref{lem:read}. Indeed, in $L[r,w]$
we can compute the marked ordinals, the pairing and the bit
test in $L[r]$. Thus the condition that the table record exactly one answer
and that this answer be admissible is $\Sigma^1_3$. For this fixed $w$, use
countable choice to collect the first-block witnesses for all
legal integer markings and all $k$ into one real. The remaining
checks together~are~$\Pi^1_2$.

The resulting condition on $w$ depends only on its order type,
by the relabeling observation above. For finite order types
impose no condition. By Lemma~\ref{lem:ordinal} with $m=3$,
requiring this condition for every $w\in\WO$ still gives a
$\Sigma^1_3$ formula.

In $X$, fix a witness to the first real quantifier of the
resulting $\Sigma^1_3$ formula for the entire table. This witness belongs to $Y$. To see that the remaining
$\Pi^1_2$ check is absolute, we apply
\cite[Theorem~8F.10(i)]{Mos} to each model separately,
comparing it with the outer universe. In $Y$ the formula therefore covers every $w\in\WO^Y$,
including codes for order types uncountable in $X$. At each legal input the table must record exactly one answer,
and that answer must be admissible. The transfer argument
does not require the recorded answer to be the least admissible
one in $Y$.
\end{proof}

\subsection{Recovering the whole solution}

\begin{lemma}\label{lem:capture}
Suppose $S\upharpoonright\beta$ is countable for each $\beta<\theta$.
For every table $C$ valid for $z$,
\[
               A\cap\beta\in L[C]\qquad(A\in S,\ \beta<\theta).
\]
If in addition $C=D_\theta(r)$ and $G_{\ZFC}(b)$ holds with $z,r\in M_b$,
then
\[
          S=\{A\in\Pow(\theta)^{M_b}:
                   L[A,z]\models\varphi(A,\theta,z)\}\in M_b.
\]
\end{lemma}
\begin{proof}
Fix $A\in S$.

\smallskip\noindent\emph{Bounded parts.}
Finite subsets of $\omega$ belong to $L$, so fix
$\omega\leq\beta<\theta$. For each $k$ let $E_k$ consist of
the surjections $g:\omega\to\beta$ for which
\[
 B_i(k,n,v_g,z)\quad\Longleftrightarrow\quad a_{v_g}(A)(n)=i
                  \qquad(n\in\omega,\ i=0,1).
\]
The sets $E_k$ cover all surjections by Lemma~\ref{lem:traces}.
By the Baire category theorem \cite[Exercise~2H.2]{Mos},
some $E_k$ is nonmeager. By
\cite[Theorem~2.7]{KW} it is comeager in a cylinder $[s]$.

Fix this cylinder $[s]$ and this index $k$ for the given
$A,\beta$. Since the definition of $E_k$ tests all $n$ at once,
the same $s,k$ work for every $\xi<\beta$. For each $\xi<\beta$ and each
$g\in E_k\cap[s]$, the only available answer at
$(k,n_g(\xi),v_g,z)$ is the bit of $A$ at $\xi$. The set in
\eqref{eq:cylinder} for the opposite bit lies in
$[s]\smallsetminus E_k$ and is therefore meager in $[s]$.
Thus every valid table gives
\[
              A\cap\beta=\{\xi<\beta:C(\beta,s,k,\xi)=1\},
\]
where the notation on the right denotes the recorded answer.
Since $s$ is a finite string of ordinals, this set belongs to
$L[C]$. The cylinder and the formula-pair index $k$ may depend on $A,\beta$.

Now let $M=M_b$ be as in the second assertion. It contains
$C$ because it contains $r$ and computes $D_\theta(r)$ in
the same $L[r]$. Consequently every $A\cap\beta$ belongs to
$M$. We have not asked $M$ to verify admissibility.

\smallskip\noindent\emph{Recovering $A$ in $M$.}
The preceding argument does not put the sequence of bounded
parts in $M$. Instead take $t$ with $A=D_\theta(t)$, and apply
Lemma~\ref{lem:supply} to $b\oplus t$. The resulting model $N$
contains $b,t$ and hence $A$. By Section~\ref{subsec:tables},
$M_b\subseteq L[b]\subseteq N$, and $N$ decodes $b$ as the
same class $M_b$. Thus $N$ satisfies
\[
                     \forall\beta<\theta\ (A\cap\beta\in M_b).
\]
Apply Lemma~\ref{lem:shift} to $N$ with indices
$\rho=\theta$ and $\lambda=\theta+\omega$.
The resulting map $\sigma:N\to N$ fixes $b$ and every ordinal
below $\theta$, and $\sigma(\theta)=e_{\theta+\omega}>\theta$,
where the indiscernibles are those of $N$.
Since $b$ still defines the same class $M_b$ in $N$, elementarity
gives in $N$
\[
   \forall\beta<\sigma(\theta)\;(\sigma(A)\cap\beta\in M_b).
\]
We can now take $\beta=\theta$. Since $\sigma$ fixes each
ordinal below $\theta$, this gives
\[
                           A=\sigma(A)\cap\theta\in M_b.
\]
Thus every solution belongs to $M$. Conversely, if $B\in\Pow(\theta)^M$ passes the test in $M$,
it passes the test in the ambient universe as well, since the
two universes have the same $L[B,z]$. Thus Separation in $M$ applied to $\Pow(\theta)^M$
produces exactly $S$.
\end{proof}

To well-order $S$ we will compare bounded parts of solutions in
the canonical well-order of $L[C]$. For this we need only the
first assertion of Lemma~\ref{lem:capture}. We will use the
second assertion in the proof of Theorem~\ref{thm:C} to recover
the entire solution domain at height $\theta_Y$.

\Needspace{14\baselineskip}
\begin{theorem}\label{thm:thin}
In $T_D$ the following are equivalent:
\begin{enumerate}
\item $S$ is well-orderable.
\item $S\upharpoonright\beta$ is countable for every $\beta<\theta$.
\item $S$ admits an injection into $\theta$.
\item $S\subseteq\HOD_z$.
\item There is no injection of $\R$ into $S$.
\end{enumerate}
Here countable includes finite and empty. Under these conditions
$S$ itself belongs to $\HOD_z$.
\end{theorem}
\begin{proof}
A well-orderable family has well-orderable projections. Each
projection can be coded by reals using one injection of its
base into $\omega$. A well-orderable set of reals is countable by
\cite[Theorem~2.13]{KW} and \cite[Fact~3.20]{CJT}, applied at
$\omega$. Thus (1) implies both (2) and (5). Conversely, if (2) fails, the first alternative of
Lemma~\ref{lem:traces} is impossible at a code for that base,
so (5) fails.

Assume (2). We show that $S$ has a well-order definable from
$z$ and ordinals. Take the table $C$ of least admissible
answers from Lemma~\ref{lem:tables}. By Lemma~\ref{lem:capture}
all proper initial segments of all solutions belong to $L[C]$.
We compare these segments using the canonical well-order of
$L[C]$, which is definable from $C$ \cite[proof of Theorem~13.22]{Jech}.

For each real $x$ put
\[
               \mathcal B_x=\{D_\theta(t):t\in\R\cap L[x]\}.
\]
Computing $\mathcal B_x$ inside $L[x]$ gives the same family,
since each $D_\theta(t)$ is read in $L[t]$ with the same
ordinal parameter $\theta$. By the proof of
Lemma~\ref{lem:certificate}, $\theta$ is strongly inaccessible
in $L[x]$. Thus $L[x]$ has fewer than $\theta$ reals and
computes $|\mathcal B_x|<\theta$. For each unequal pair take the successor
of the first ordinal where the two sets differ. Since $\theta$ is regular in $L[x]$, the supremum of these
successors is below $\theta$. It is the
least $\beta_x$ such that restriction to $\beta_x$ separates
the distinct members of $\mathcal B_x$. Both $\mathcal B_x$ and $\beta_x$
depend only on the Turing degree of $x$.

For distinct $A,B\in S$ define $A\prec B$ if on a Turing cone
of $x$ we have $A,B\in\mathcal B_x$ and $A\cap\beta_x$
precedes $B\cap\beta_x$ in the canonical well-order of $L[C]$.
Indeed, once $x$ computes representatives for $A$ and $B$
in \eqref{eq:D}, both belong to $\mathcal B_x$ and their
restrictions are distinct. Martin's cone theorem
\cite[Theorem~2.9]{KW} therefore gives exactly one direction.
Suppose $A\prec B$ and $B\prec A'$. For every $x$ on the
intersection of the two witnessing cones, all three sets belong
to $\mathcal B_x$. Both comparisons use the same cutoff $\beta_x$
and the same well-order of $L[C]$. Hence $A\prec A'$. If there
were a descending sequence, take a single $x$ on all the
corresponding cones, using countable choice of their bases and
a countable join. The restrictions at this one $\beta_x$ would
descend in the well-order of $L[C]$. By $\DC$ this proves
well-foundedness.

The order $\prec$ is definable from $z$ and ordinals, since
both $S$ and $C$ are. Each solution is thus definable from
$z$ and its ordinal position. As the solutions are sets of
ordinals, this gives (4) and $S\in\HOD_z$. Conversely the
canonical well-order of $\HOD_z$ restricted to $S$ gives (1)
from (4).

Finally, if $S$ is well-orderable but does not inject into
$\theta$, then $\omega_2$ injects into $S$ and hence into
$\Pow(\omega_1)$. This contradicts boldface GCH at $\omega_1$
under $\AD$, as used by Chan, Jackson and Trang
\cite[Fact~3.20 and proof of Theorem~3.23]{CJT}. Thus (1)
implies (3), and an injection into $\theta$ gives (1) directly.
\end{proof}

For well-orderable $S$, the bound in (3) thus follows from boldface GCH at $\omega_1$. Caicedo and Ketchersid \cite[Theorem~1.4]{CK} prove the
dichotomy between well-orderability and an injection of the reals
for arbitrary sets under $\AD^+$ when $V=L(T,\R)$ for some set
of ordinals $T$ or $V=L(\Pow(\R))$.
Here we prove the dichotomy in $T_D$ for the family $S$ defined
by the fixed test in $L[A,z]$.
No simultaneous enumeration of its countable projections is used.

\subsection{Comparing the two domains}
For an ordinal $\lambda$ and an inner model $M$ containing $z$,
write $S^M_\lambda$ for the solutions obtained in $M$ with
$\lambda$ in place of $\theta$. Here $\lambda$ need not be the first uncountable ordinal of $M$.

\begin{proof}[Proof of Theorem~\ref{thm:C}]
Let $\theta=\theta_X$, $\eta=\theta_Y$ and $j=j_{XY}$.
In $X$ choose a real $r$ representing a table valid for $z$.
By Lemma~\ref{lem:tables}, $D_\eta(r)$ is valid for $z$ in $Y$.

We first recover $S_Y$ in an auxiliary model, using the
well-orderability assumption in $Y$. We then recover $S_X$
in that same model using the identity $A=j(A)\cap\theta$ for $A\in S_X$.

Fix a formula of the two-sorted language with parameters in
$\mathfrak S_X$. For its finitely many solution parameters
$A_i$ choose $t_i\in\R^X$ with $A_i=D_\theta(t_i)$.
Apply Lemma~\ref{lem:supply} in $X$ to the join of $z,r$ and
these $t_i$, allowing the list of solutions to be empty.
The resulting code $b$ also belongs to $Y$ and decodes there
to the same model $M=M_b$ of $\ZFC$. Since $Y$ regards $S_Y$
as well-orderable, Theorem~\ref{thm:thin} gives countable
bounded projections in $Y$. Apply Lemma~\ref{lem:capture}
there with the table $D_\eta(r)$ and this $M$ to get
$S^M_\eta=S_Y$.

For each $A\in S_X$, \eqref{eq:relative} gives
$j(A)\in S_Y=S^M_\eta$. Thus $M$ contains $j(A)$ as well as
the ordinal $\theta$. Intersecting in $M$ gives
\[
                     A=j(A)\cap\theta\in M .
\]
The test in $L[A,z]$ is absolute, so $S_X\subseteq S^M_\theta$.
Conversely, $M\subseteq L[b]\subseteq X$ by Section~\ref{subsec:tables}.
Each member of $S^M_\theta$ therefore belongs to $X$ and passes
the same test there. We have obtained in a single model the two equalities
\begin{equation}\label{eq:both}
                      S^M_\theta=S_X,\qquad S^M_\eta=S_Y .
\end{equation}
In particular a well-order of $S^M_\theta$ in $M$, with its
isomorphism to an ordinal, witnesses well-orderability in $X$.

As in Section~\ref{sec:comparison}, the shift on this $M$
sends $\theta$ to $\eta$ and fixes $z$, the $t_i$ and the
ordinal parameters. It therefore sends $A_i$ to
$D_\eta(t_i)=j(A_i)$ by \eqref{eq:direct}.
Inside $M$, define each sort and each additional relation
from the height and $z$, and relativize the given formula
to these sorts. By \eqref{eq:both}, its solution quantifiers
range over all of $S_X$ at $\theta$ and all of $S_Y$ at $\eta$.
Absoluteness of the relative constructible tests gives the
intended interpretation of the additional relations at both heights.
Elementarity of the shift proves the result for the given formula.
\end{proof}

\section{Examples and limits of the comparison}\label{sec:examples}

\subsection{Constructible initial segments}
Take the solutions $A\subseteq\theta$ for which $L[A]$ satisfies
\[
                      \forall\beta<\theta\ (A\cap\beta\in L).
\]
Fix $\beta<\theta$. The projection $S\upharpoonright\beta$ is
contained in $\Pow(\beta)^L$, a well-orderable family on a
countable base. An injection of $\beta$ into $\omega$ therefore codes the
projection by a well-orderable set of reals,
which is countable by the argument for $(1)\Rightarrow(2)$
in the proof of Theorem~\ref{thm:thin}. By
Theorem~\ref{thm:thin} the branch domain is well-orderable, so
Theorem~\ref{thm:C} applies to all branches, including the singletons.

In fact the solutions are precisely $\Pow(\theta)^L$. Given a
solution, choose $t$ with $A=D_\theta(t)$ and take a model $M_b$
containing $t$ by Lemma~\ref{lem:supply}. Since $M_b$ computes $D_\theta(t)$ correctly and has the same
constructible universe, it satisfies the displayed condition
for $A$. Apply Lemma~\ref{lem:shift} as in
Lemma~\ref{lem:capture}, with indices $\theta$ and $\theta+\omega$.
The resulting shift $\sigma$ fixes each ordinal below $\theta$
and satisfies $\sigma(\theta)>\theta$.
Taking $\beta=\theta$ in the shifted condition gives
$A=\sigma(A)\cap\theta\in L$. The other inclusion is immediate.

\subsection{Failure of reflection}
For this example only, suppose the outer universe has an increasing
$\omega$-sequence of Woodin cardinals and a measurable cardinal
$\kappa$ above them. Put $Y=L(\R)$, formed with all the outer
reals. Woodin's theorem gives $\AD$ in $Y$
\cite[Theorem~8.24]{Neeman}, and Kechris's theorem applied in
$Y$ gives $\DC$ there, since $L(\R)^Y=Y$
\cite[Theorem~2.6]{KW}.

Consider the parameter-free $\Sigma^1_3$ assertion
\[
                            \chi:\quad \exists b\,G_{T_D}(b).
\]
It holds in $Y$. Indeed $V_\kappa^Y$ is a transitive set model
of $T_D$. For an instance of Replacement, fix $a\in V_\kappa^Y$ and
a formula with parameters in $V_\kappa^Y$ defining a function
on $a$ over this structure.
Using the satisfaction relation for this set structure, $Y$
can form the range of the function.
In the outer universe, $\kappa$ is strongly inaccessible
\cite[Theorem~2.8]{Kan}, so $|a|<\kappa$. Regularity there
bounds the ranks of all values below $\kappa$, placing the range
in $V_\kappa^Y$. Power sets relative to
$Y$ stay below $\kappa$, as do the countable sequences required
by $\DC$, and determinacy involves only low ranks. The ordinal
height of $V_\kappa^Y$ is $\kappa$, which is measurable in the
outer universe. There we apply \cite[Proposition~3.5]{Spectra}
to $V_\kappa^Y$ with the empty real as the prescribed parameter.
The resulting code belongs to $Y$ since $Y$ contains every
real, and the decoding is absolute.

We use the minimal-height argument from the proof of
\cite[Proposition~8.1]{Common}. In the outer universe choose a successful code for $T_D$ whose
decoded class $X$ has the least possible $\omega_1^X$.
If $X\models\chi$, fix a witnessing code $b\in\R^X$.
It decodes to the same class $M$ in $X$ and in the outer universe. In $M$ the ordinal $\omega_1^M$ is uniquely
definable without parameters. The witness clause for the table
on the empty order therefore gives it an address with empty
support. Let $d_0$ be the first indiscernible decoded from $b$.
The rank bound for that address and the countability
of $d_0$ in $X$ (Section~\ref{subsec:shift}) give
\[
                         \omega_1^M<d_0<\omega_1^X.
\]
This contradicts the choice of $X$. Hence $X$ does not satisfy $\chi$, while
$\R^X\subseteq\R^Y$. By Proposition~\ref{prop:prenex}, $\chi$ translates to a
$\Sigma_1$ sentence with only the distinguished ordinal named.
This sentence holds in $(H_Y,\in,\theta_Y)$ and fails in
$(H_X,\in,\theta_X)$, witnessing the failure of $\Sigma_1$
reflection for $j_{XY}$ in the comparison of Theorem~\ref{thm:B}.
Since $\neg\chi$ is a parameter-free $\Pi^1_3$ sentence true
in $X$ but not in $Y$, Corollary~\ref{cor:ordinal} gives
$\lambda_Y(\varnothing)<\lambda_X(\varnothing)$.

This pair also separates two hypotheses in Theorem~\ref{thm:C}.
First retain the test in $L[A]$. Take as solutions the sets
$A\subseteq\omega$ for which $L[A]\models G_{T_D}(A)$.
By absoluteness of decoding, the solution sort is empty in $X$
and nonempty in $Y$. Thus well-orderability in the source
alone does not suffice.

Next retain well-orderability in both models, but evaluate
$A=\varnothing\land\chi$ in each model itself. The solution
sort is empty in $X$ and is $\{\varnothing\}$ in $Y$.
The two structures disagree on the existence of a solution.

\clearpage
\section*{AI disclosure}
This work was developed with the assistance of GPT-6.3 Astra.

\bibliographystyle{amsplain}
\bibliography{references}
\end{document}